\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{microtype,xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{193B54}
\definecolor{link}{HTML}{125C78}
\usepackage[colorlinks,linkcolor=link,urlcolor=link,citecolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark,enumitem}
\hypersetup{pdftitle={Bohr recurrence and the four-color threshold on the integers},
 pdfauthor={Ryan Alweiss (submitting contributor)}, pdfcreator={Codex (GPT-6.3 Astra Persistent) with LaTeX},
 pdfsubject={Four colors suffice for a Bohr recurrent integer distance graph and three colors do not. 100\% AI-generated preprint.},
 pdfkeywords={four-coloring, Bohr recurrence, chromatic recurrence, Cayley graphs, syndetic sets, Katznelson}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Cay}{\operatorname{Cay}}
\newcommand{\E}{\mathbb E}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Bad}{\mathcal B}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\phase}{\mathrm e}
\newcommand{\ii}{\mathrm i}

\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=1.55em}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Bohr recurrence and the four-color threshold\\[4pt] on the integers\par}
  \vspace{9pt}
  {\normalsize Ryan Alweiss \textit{(submitting contributor)}\par}
  \vspace{4pt}
  {\small\color{ink} 100\% AI-generated by Codex (GPT-6.3 Astra Persistent) \quad\textperiodcentered\quad Preprint \quad\textperiodcentered\quad 12 December 2026\par}
\end{center}
\begin{abstract}
The smallest possible chromatic number of a Bohr recurrent distance
graph on the integers is four. We construct a symmetric Bohr recurrent
set $S$ containing $1$ and a proper four-coloring of $\Cay(\Z,S)$.
In fact there is a map from $\Z$ to the two-sphere for which the images
of the endpoints of an edge approach antipodes uniformly as its length
tends to infinity through $S$. The construction uses random sums indexed
by successive groups of coordinates. A small sum provides information
about the signed lengths of walks, and a large sum provides a point on
a sphere. We combine these two kinds of information by interpolation.
For the lower bound we recall why a proper three-coloring gives a single
circle character separating $S$ from zero.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given a coloring of the integers, which distances can never occur
between two integers of the same color? With two colors, as soon as one
distance $s$ is forbidden, translation by $s$ interchanges the colors
and $2s$ is a period. With three colors, even an aperiodic coloring has
a strong restriction. There is an $\alpha\in\R$ such that every
forbidden distance $s$ satisfies $\norm{s\alpha}_{\T}\ge 1/3$.
We show that with four colors every finite list of such tests can fail,
even if we allow an arbitrarily small positive margin.

Here $\T=\R/\Z$, $\norm{x}_{\T}$ denotes distance to the nearest
integer, and $\norm{z}_\infty=\max_i\norm{z_i}_{\T}$ on $\T^d$.
A set $S\subseteq\Z\setminus\{0\}$ is \emph{Bohr recurrent} if it meets
every basic Bohr neighborhood of zero
\[
 B(\alpha,\eta)=\{s\in\Z:\norm{s\alpha}_\infty<\eta\},
 \qquad d\ge1,\quad \alpha\in\T^d,\quad \eta>0.
\]
For $S=-S$ the graph $\Cay(\Z,S)$ has vertex set $\Z$, with $x,y$
adjacent if $y-x\in S$. We write $\chi$ for chromatic number.

\begin{theorem}\label{thm:main}
There is a symmetric Bohr recurrent set $S\subseteq\Z\setminus\{0\}$
containing $1$ for which $\chi(\Cay(\Z,S))=4$. For every symmetric
Bohr recurrent $S'\subseteq\Z\setminus\{0\}$ one has $\chi(\Cay(\Z,S'))\ge4$.
The set $S$ in the construction and a proper four-coloring can both be
chosen computable.
\end{theorem}

In particular, four colors suffice for a counterexample to Katznelson's
question even when $S$ must generate $\Z$. For the set in
Theorem~\ref{thm:main}, given any positive reals $\alpha_1,\ldots,\alpha_d$
and any $\eta>0$, there is a \emph{single} positive $s\in S$ with
\[
 \norm{s\alpha_i}_{\T}<\eta\qquad(1\le i\le d).
\]
Indeed we can reduce the frequencies modulo one and use symmetry.
Conversely, every element of $\T$ has a positive real representative.

\subsection{The recurrence question}
A set of distances is \emph{chromatically recurrent} if every finite
coloring has a monochromatic pair at one of those distances. Such
a set is Bohr recurrent. Indeed, color $x$ by the cell of $x\alpha$
in a finite partition of $\T^d$ into sets of diameter less than $\eta$.
Katznelson~\cite[\S4]{Kat} asked about the converse, equivalently
whether Bohr recurrence implies topological recurrence. For the
equivalence see Host, Kra and Maass~\cite[Theorem~2.3]{HKM}.

\newpage
An older form of the problem concerns a set $A\subseteq\Z$ with
bounded gaps, also called a \emph{syndetic} set. In 1954
F\o lner~\cite[Theorem~3]{FolA} showed that for such an $A$ there is
a Bohr neighborhood $B$ of zero for which
\[
 d^*\big(B\setminus(A-A)\big)=0,\qquad
 d^*(E)=\limsup_{N\to\infty}\ \sup_{x\in\Z}
 \frac{|E\cap\{x+1,\ldots,x+N\}|}{N}.
\]
Veech~\cite[Theorem~4.1]{Vee} obtained this conclusion in 1968
in the study of minimal dynamical systems. Could one remove the
exceptional set of zero upper Banach density by shrinking the
neighborhood? See Ruzsa~\cite[p.~12, after Theorem~F]{Ruz} and
the historical account in Glasscock, Koutsogiannis and
Richter~\cite[\S1.2]{GKR}.

To see the connection, suppose $\Cay(\Z,S)$ has a finite proper
coloring. In the closure of its translates in the product topology
take a minimal nonempty closed shift-invariant subset. It exists by
compactness and the chain intersection property, and all its points
are still proper colorings. In any one of them the positions of a
color that occurs form a syndetic set $A$. Indeed, the translates
of the corresponding one-symbol cylinder cover the minimal set and
a finite subcover suffices. Now $(A-A)\cap S=\varnothing$. Conversely,
if $A$ is syndetic and its differences miss $S$, write $\Z=A+F$ with
$F$ finite and color $x$ by a choice of $f\in F$ with $x-f\in A$.
This gives a proper coloring. For the example in Theorem~\ref{thm:main},
the exceptional set $B\setminus(A-A)$ itself meets every Bohr
neighborhood $B'$ of zero, since $S$ meets $B\cap B'$.

Alweiss~\cite[Theorem~1.14]{Alw} gave a negative answer to a
multiple recurrence analogue involving three-term progressions.
Avoiding such triples still allows monochromatic pairs at the same
distances. Alweiss conjectured a negative answer for pairs as
well~\cite[Conjectures~3.1 and~3.2]{Alw}. The earlier AI-generated
note~\cite[Theorem~1]{First} constructed a Bohr recurrent set with a
coloring by $48^2=2\,304$ colors. Its proof used four colors on certain
small subgraphs. It used additional colors to combine parts of the
finite construction and again to pass to the integers. Here we combine
the parts by continuous maps and assign colors only at the very end.

An instructive four-color family is
$D_k=(2\Z+1)\cup 2^k(2\Z+1)$ for $k\ge1$. Its chromatic number is
four by Kang and Maharaj~\cite[Theorem~2 and Corollary~3]{KM}.
As observed in~\cite[Proposition~8]{Astra}, the best single-character
margin $\sup_{\alpha\in\T}\inf_{s\in D_k}\norm{s\alpha}_\T$
is $2^{-k-1}$. Yet the two frequencies $1/2$ and $1/2^{k+1}$ give
margin $1/2$ between them. Theorem~\ref{thm:main} gives one set for
which every finite list has margin zero.

\subsection{Ideas and attribution}
In August 2026 Ryan Alweiss suggested adapting equivariant maps from
Steven Raanes's work on the weak Hedetniemi conjecture to abelian
Cayley graphs. In particular, he proposed seeking maps that change
little when a few coordinates of a word are changed. This suggestion
informed the two-sphere argument in~\cite[\S4.1]{First}. In
Sections~\ref{sec:finite}--\ref{sec:assembly} we construct maps that
vary little under arbitrary changes to individual coordinates of two
specified types, while responding to larger translations by a
prescribed rotation.

The connection with Raanes~\cite[Definition~3.1 and Lemmas~3.2, 3.6]{Raa}
is the passage from approximate equivariance to a coloring. A continuous
map intertwining two isometries of compact spaces carries pairs close
to the graph of the first isometry to pairs close to the graph of the
second. Our final isometry is the antipodal map on $S^2$.
Zeiss~\cite[\S3.1, footnote~2]{Zei} reports a gap in the four-color
product argument in~\cite{Raa}. We use no product theorem from that
paper. Our sphere maps use the freedom to choose the cyclic order
after the dimension, following~\cite[\S7]{First}.
Section~\ref{sec:top} proves the precise version needed.

\paragraph{Authorship and review.}
This manuscript is 100\% AI-generated by Codex (GPT-6.3 Astra Persistent). Ryan Alweiss
asked whether the bound could be reduced to four and is the submitting
contributor. The proof has been checked by AI agents only.
\newpage
\section{Why three colors cannot suffice}\label{sec:lower}

We give an averaging proof of the integer case of the AI-generated
note~\cite[Theorem~1 and Corollary~2]{Astra}, which also records
that Bryna Kra obtained the three-color result by asking an AI.
For winding numbers on closed walks see Krebs and
Sankar~\cite[Definition~3.5 and Proposition~3.6]{KS}.

\begin{proposition}\label{prop:lower}
Let $S=-S\subseteq\Z\setminus\{0\}$. Suppose $c:\Z\to\T$ satisfies
\[
 \norm{c(x+s)-c(x)}_\T\ge \sigma
 \quad(x\in\Z,\ s\in S),\qquad 1/4<\sigma\le 1/2 .
\]
Then some $\alpha\in\T$ satisfies $\norm{s\alpha}_\T\ge\sigma$ for
all $s\in S$.
\end{proposition}

\begin{proof}
We may assume that $S$ generates $\Z$. Indeed the empty case is
immediate, and if $\langle S\rangle=q\Z$, apply the generating case
to $x\mapsto c(qx)$ and $S/q$. A resulting character with frequency
$\beta$ gives the desired one by taking $q\alpha=\beta$.

For $s\in S$ let $b_s(x)$ be the real representative of
$c(x+s)-c(x)-1/2$ in $[-a,a]$, where $a=1/2-\sigma<1/4$.
The two ways of walking from $x$ to $x+s+t$ give
\[
 b_s(x)+b_t(x+s)-b_t(x)-b_s(x+t)\in\Z .
\]
Its absolute value is at most $4a<1$, so
\begin{equation}\label{eq:square}
 b_s(x+t)-b_s(x)=b_t(x+s)-b_t(x).
\end{equation}
For any relation $s_1+\cdots+s_k=0$ in $S$ put $u_j=s_1+\cdots+s_j$
and $u_0=0$. By~\eqref{eq:square} the sum
$B(x)=\sum_{j=1}^k b_{s_j}(x+u_{j-1})$ satisfies, for each $t\in S$,
\[
 B(x+t)-B(x)=
 \sum_{j=1}^k\big(b_t(x+u_j)-b_t(x+u_{j-1})\big)=0 .
\]
Thus $B$ is constant because $S$ generates $\Z$. The definition of
$b_s$ gives $B(x)+k/2\in\Z$ by summing the circle increments.

By countability and boundedness, choose a subsequence of intervals
$[-N,N]$, $N\to\infty$, along which every $b_s$ has a limiting
average $\rho_s$. Translating an interval by any
fixed integer does not change these limits. Averaging the constant
sum gives $\sum_j(\rho_{s_j}+1/2)\in\Z$. Thus
$s\mapsto\rho_s+1/2\bmod 1$ respects every relation, including
$s+(-s)=0$, and extends to a character of $\Z$. Its values on $S$
belong to $[\sigma,1-\sigma]$.
\end{proof}

Using $0,1/3,2/3$ for three colors proves the lower bound in
Theorem~\ref{thm:main}.

\begin{corollary}\label{cor:circle}
Every symmetric Bohr recurrent set $S$ of nonzero integers satisfies
\[
 \sup_{c:\Z\to\T}\ \inf_{\substack{x\in\Z\\ s\in S}}
 \norm{c(x+s)-c(x)}_\T\le 1/4 .
\]
For the set in Theorem~\ref{thm:main} equality holds, with the
supremum attained.
\end{corollary}
\begin{proof}
A larger separation gives a character contradicting Bohr recurrence.
For equality, place the four colors to be constructed a quarter-turn apart.
\end{proof}

To see why~\eqref{eq:square} can fail at the endpoint, repeat $0,1,3,2$
along the integers, with $j$ denoting $j/4$ in $\T$. For steps
$\pm1,\pm2$ the separation is at least $1/4$. Starting at zero, the
steps $1,2,-1,-2$ visit $0,1,2,3,0$. The four increments $b$ sum to $-1$.
\newpage
\section{A finite rotation problem}\label{sec:reduction}

Write $C_q=\Z/q\Z$, $\phase(t)=\exp(2\pi\ii t)$ and $\zeta_q=\phase(1/q)$.
Except for the indicated torus norms, norms are Euclidean. We use the
unit sphere $S^{2D-1}\subset\C^D$ with the action of a cyclic group
by simultaneous scalar multiplication. The letter $m$ and the other
orders used for these sphere actions are powers of two at least four.
The finite groups carrying the distance graphs can have odd order.

\begin{proposition}[Finite rotation]\label{prop:finite}
Given a power of two $m\ge4$, an integer $d\ge1$, $0<\eta<1/8$ and $\delta>0$, there are a finite
cyclic group $C_Q$, a set $E\subset C_Q\setminus\{0\}$ and a function
$f:C_Q\to S^3$ such that
\begin{align}
 &\text{for each homomorphism }\gamma:C_Q\to\T^d
       \text{ there is an }e\in E\text{ with }\norm{\gamma(e)}_\infty<\eta,
            \label{eq:hit}\\
 &\norm{f(v+e)-\zeta_m f(v)}<\delta
           \qquad(v\in C_Q,\ e\in E). \label{eq:rotate}
\end{align}
\end{proposition}

The set $E$ is directed. We take negatives only after constructing
the distances in $\Z$. The distinction matters. A step that gives
nearly a quarter-turn in one direction gives nearly a quarter-turn
in the opposite direction when reversed. A single prescribed rotation
in~\eqref{eq:rotate} will allow us to combine all the finite groups
before assigning a color.

We will keep the target of the finite maps equal to $S^3$ even
as we introduce many more coordinates. Here is the topological input,
proved in Section~\ref{sec:top}.
\begin{lemma}[Cyclic sphere maps]\label{lem:sphere}
For each integer $D\ge1$ and each power of two $m\ge4$ there is a power of two $s$ divisible by
$m$ and a continuous map
\[
 \Phi:S^{2D-1}\longrightarrow S^3,\qquad
 \Phi(\zeta_s z)=\zeta_m\Phi(z).
\]
\end{lemma}

\subsection{How the proof works}
Here is the main difficulty with~\eqref{eq:rotate}. A normalized
complex sum can transform almost as prescribed on a large set, but
the normalization is unstable where the sum is small. We use a
sequence of vector-valued sums, with one sum for each of $n$ possible
types of step, called axes. At each vertex we choose a real level
in $[0,n]$. For each integer $k$ within distance strictly less than
one of this level, we split the axes into three parts.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \underbrace{1,\ldots,k}_{\text{real heights}}&
 \underbrace{k+1}_{\text{one auxiliary coordinate}}&
 \underbrace{k+2,\ldots,n}_{\text{rotation of a large sum}}
\end{array}
\]
The left or right part may be empty. For $k=n$ only the first part
is needed. A height for axis $j$
moves by nearly one on its own steps and by nearly zero on the others.
We obtain these heights where some sum with a sufficiently large
index is small nearby. The reason is probabilistic. A walk with
substantial net motion on an early axis would encounter many independent
tests, because the random data for every later sum include that axis.
We make the probability of a small value at every test small enough
to sum over all possible walks of a fixed length.

There is a second problem. A step in the first two parts can change
the large sum in the third part almost arbitrarily. To handle it,
we keep an array of nearby sums. Such a step translates an index of
the array. A height that moves by one in the same direction lets us
interpolate the array so that the effect of the translation is small.
Afterwards we use the height once more, this time to supply the
rotation itself. We remove the index $k+1$ last. It needs less accurate control
than the preceding indices. This distinction makes it possible to
choose $n$ without circularity.

Sections~\ref{sec:interp}--\ref{sec:assembly} prove
Proposition~\ref{prop:finite}. In Section~\ref{sec:integer} we pair the
finite maps by tensor products and apply Lemma~\ref{lem:sphere}
repeatedly. A Hopf map then gives nearly antipodal points on $S^2$.
\newpage
\section{Interpolating a translated array}\label{sec:interp}

Suppose a move replaces a list $Z(d)$ by its translate
$Z'(d)=Z(d+1)$, and at the same time a real parameter $t$ increases
by one. With an infinite list and integer $t$ we could just read
$Z(-t)$, since $Z'(-t-1)=Z(-t)$. We need a version for finite lists
that tolerates small errors in $t$ and also respects rotations.

For a real argument $u$ let
\[
 \beta(u)=
 \begin{cases}
 \cos(\pi u/2),& |u|\le1,\\
 0,& |u|>1.
 \end{cases}
\]
Among $\beta(u-j)$, $j\in\Z$, at most one even and one odd index
have positive weight, and the squares of the weights sum to one.
The function $\beta$ is $\pi/2$-Lipschitz. We use this interpolation
at several scales.

\begin{lemma}\label{lem:interpolate}
For each output order $m$ and each $\rho>0$ there are an input order
$s$ divisible by $m$, a positive integer $B$ divisible by $m$, a
tolerance $0<c<1/4$ and a map
\[
 \mathcal I(t,Z)\in S^3,\qquad
 t\in\R/(2B\Z),\qquad Z:\{-B-2,\ldots,B+2\}\longrightarrow S^3
\]
with the following property. Let $e,b\in\{-1,0,1\}$. Suppose $t,t'$
have real lifts with $|t'-t-e|<c$, and
\begin{equation}\label{eq:match}
 \norm{Z'(d-e)-\zeta_s^b Z(d)}<c
 \quad\text{whenever both indices belong to the array.}
\end{equation}
Then
\[
 \norm{\mathcal I(t',Z')-\zeta_m^b\mathcal I(t,Z)}<\rho .
\]
The same conclusion holds for real $t,t'$ by reduction modulo $2B$.
\end{lemma}

\begin{proof}
Take $s$ and $\Phi:S^{15}\to S^3$ from Lemma~\ref{lem:sphere}
with $D=8$. We first build a unit vector $V(t,Z)\in\C^8$.

Fix a real lift of $t$ and write $q=\lfloor t\rfloor$,
$u=t-q$, $a=\cos(\pi u/2)$, $b_0=\sin(\pi u/2)$.
For $p\in B\Z$ with $\beta((t-p)/B)>0$, put
\[
 U=Z(p-q),\qquad W=Z(p-q-1),\qquad
 A_p(t,Z)=\big(a^2 U+b_0^2 W,\ a b_0(U-W)\big)\in\C^4 .
\]
Both indices have absolute value at most $B+1$.
The two components are arranged so that
\[
 \norm{A_p(t,Z)}^2=a^2\norm U^2+b_0^2\norm W^2=1.
\]
When $t$ crosses an integer, the old $W$ becomes the new $U$,
and the second component vanishes at the crossing. Thus the formula
is continuous there even for unrelated adjacent entries of $Z$.

Put $\beta((t-p)/B) A_p(t,Z)$ in the block of $\C^4\oplus\C^4$
indexed by the parity of $p/B$, and put zero in any unused block.
This defines $V(t,Z)\in S^{15}$. Replacing $t,p,q$ by
$t+2B,p+2B,q+2B$ leaves the vector unchanged. For fixed $Z$ it is
Lipschitz in $t$ with an absolute constant. Indeed the derivatives
between consecutive integers are bounded absolutely, and a block
can change its index $p$ only at weight zero.

First compare $V(t+e,Z')$ with $\zeta_s^b V(t,Z)$. For the same $p$
active at both arguments, the fraction $u$ is unchanged and $q$
increases by $e$. The two input entries thus match
by~\eqref{eq:match}, with error less than $c$. Applying the norm
identity for $A_p$ to the two error vectors bounds the error in $A_p$
by $c$ as well. The change of the
weight is at most $\pi/(2B)$. Any $p$ present at just one argument
has weight at most $\pi/(2B)$ there. Summing over at most four
indices $p$, then using the Lipschitz estimate from $t+e$ to $t'$,
gives
\[
 \norm{V(t',Z')-\zeta_s^b V(t,Z)}\le C(c+B^{-1})
\]
with an absolute $C$. Take $\mathcal I=\Phi\circ V$. By uniform
continuity and equivariance of $\Phi$, it suffices to take $B$
large enough and $c$ small enough.
\end{proof}

The construction uses two different spacings. The unit spacing
matches the change of array index exactly. The spacing $B$ limits
the cost of keeping the indices in a bounded interval. In particular,
the tolerance in this lemma is independent of how many other indices
the array might have when we apply it one index at a time.
\newpage
\section{The finite group and its steps}\label{sec:finite}

Fix the parameters of Proposition~\ref{prop:finite}. The group will
have the form $G=V\times W$, a product of cyclic groups of distinct
prime orders. We will allow a \emph{reset}, meaning an arbitrary
translation in one cyclic coordinate of $V$. We first explain why it
is enough to control such translations one at a time.

Allowing a few coordinates to vary is related to the Hamming balls
in K\v r\'i\v z's construction~\cite{Kriz}, as explained by
Griesmer~\cite[\S\S2.3 and~4]{GriK}. See also the cyclic model
of Ruzsa~\cite[Lemma~6.2]{Ruz}. We need a uniform bound on the
number of coordinates that must vary in order to meet a given list
of rotation tests.

\subsection{Meeting the rotation tests}
\begin{lemma}\label{lem:reset}
There is an integer $L=L(d,\eta)$ such that for every finite product
$V$ of cyclic groups, every homomorphism $\gamma:V\to\T^d$ and every
$v\in V$, at most $L$ resets can move $v$ to a $v'$ with
$\norm{\gamma(v')}_\infty<\eta/2$.
\end{lemma}

\begin{proof}
Use the Fourier argument of~\cite[\S5]{First}. On $\T^d$ put
\[
 P(z)=\prod_{j=1}^d\left(\frac{1+\cos(2\pi z_j)}2\right)^b .
\]
All Fourier coefficients are nonnegative, and its constant coefficient
is $c_b=(4^{-b}\binom{2b}{b})^d\ge(2b+1)^{-d}$.
For $\norm z_\infty\ge\eta/2$ we have
$P(z)\le\cos^{2b}(\pi\eta/2)<c_b$ once $b$ is large. Fix such a $b$,
and let $L$ be the number of frequencies of $P$.
For each frequency $\xi$ for which $\xi\cdot\gamma$ is nontrivial,
choose a coordinate on which it is nontrivial. Independently reset
each chosen coordinate of $v$ to a uniform element. Every nontrivial
character in $P\circ\gamma$ averages to zero by its chosen coordinate,
and the others contribute nonnegative terms. Thus
$\E P(\gamma(v'))\ge c_b$, proving the claim.
\end{proof}

In addition to resets there will be \emph{main steps}, all of which
should act by the same rotation. They are indexed by an axis
$a\in\{1,\ldots,n\}$ and a set $J\subseteq\{1,\ldots,n\}\setminus\{a\}$
of size $r$. In $W$, with coordinate units $e_1,\ldots,e_n$, the step is
\begin{equation}\label{eq:W}
 w_{a,J}=r e_a-\sum_{b\in J} e_b .
\end{equation}
For $r=1$ the differences $e_a-e_b$ alone would make the $e_b$ a
clique in $W$. We instead choose $r$ large, so a change of $-1$ in a
coordinate can have a small effect compared with a change of $r$.
After fixing $r$, partition $\T^d$
into $H$ sets of diameter less than $\eta/(2r)$ and set $n=rH+1$.
For every homomorphism $\gamma:G\to\T^d$ there are $r+1$ of the
$\gamma(0,e_b)$ in a single cell. Taking one of their indices as $a$
and the others as $J$ gives
$\norm{\gamma(0,w_{a,J})}_\infty<\eta/2$.

Let $E$ consist of all main steps followed by at most $L$ resets.
Apply Lemma~\ref{lem:reset} to the $V$ part of the chosen main step
to get~\eqref{eq:hit}. The $W$ part is nonzero. In order to
prove~\eqref{eq:rotate} it therefore suffices to find $f:G\to S^3$
such that
\begin{equation}\label{eq:basic}
 \norm{f(v')-\zeta_m^{\,b}f(v)}<\kappa,\qquad
 \kappa=\frac{\delta}{L+1},
\end{equation}
where $v\to v'$ is a main step with $b=1$ or a reset with $b=0$.
In the rest of the proof $v$ denotes a vertex of the full group.

\newpage
\subsection{Parameters for interpolation}
We record the order of choices. Only the last interpolation in each
array will involve $W$, and its parameters are fixed before $n$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Take $\Phi_0:S^7\to S^3$ from Lemma~\ref{lem:sphere} with
input order $m_1$ and output order $m$. Fix $0<\tau<1$ such that
input distance less than $\tau$ implies output distance less than
$\kappa$. Put $\rho_1=\tau/32$ and choose an integer $R$ with
$\pi/(2R)<\rho_1$.

\item For an output order $m_j$ and accuracy $\rho_j$,
Lemma~\ref{lem:interpolate} supplies a map $\mathcal I_j$, input
order $m_{j+1}$, width $B_j$ and tolerance $c_j$. Always set
$\rho_{j+1}=c_j/2$. Do this first for $j=1$.
Choose $0<\nu<\min(c_1,\rho_1/(4\pi))$, take $r$ with $1/r<\nu/2$,
and determine $n$ as above.

\item Now make the same choices of $\mathcal I_j,m_{j+1},B_j,c_j$
for $j=2,\ldots,n$. Put
\[
 D=\max_{1\le j\le n}(B_j+2),\qquad K=nR .
\]
Choose $0<\varepsilon<\min_j c_j$ with $2\pi n\varepsilon<\rho_1/2$.
In particular $2\pi(\nu+n\varepsilon)<\rho_1$.

\item The dimension $P$ of the random vectors will be chosen in
Lemma~\ref{lem:height} using only $n,D,K,\varepsilon$.
For each $1\le i\le n$ fix a map
\begin{equation}\label{eq:big}
 \Psi_i:S^{2P-1}\longrightarrow S^3,\qquad
 \Psi_i(\zeta_{s_i} z)=\zeta_{m_{i+1}}\Psi_i(z)
\end{equation}
by Lemma~\ref{lem:sphere}. Finally take the row count $M$
sufficiently large for all the estimates below.
\end{enumerate}

\subsection{Coordinates}
For each $i$ use $M$ pairs of coordinates, called rows, and one
auxiliary coordinate. Write
\[
 V=\prod_{i=1}^n\prod_{l=1}^M(C_{p_{i,l}}\times C_{q_{i,l}}),
 \qquad W=\prod_{i=1}^n C_{u_i},\qquad
 v=((X_{i,l},Y_{i,l})_{i,l},(w_i)_i).
\]
All $2nM+n$ orders are different primes between $M^2$ and $M^3$.
For completeness, if $s=\lfloor M^3/2\rfloor$, then
$\binom{2s}{s}\ge 4^s/(2s+1)$. Each prime contributes a factor at
most $2s$, since in the factorial formula the exponent gets at most
one from each power of that prime up to $2s$. Thus there are
$\gg M^3/\log M$ primes up to $2s$, more than enough even after
discarding those up to $M^2$. By the Chinese remainder theorem $G$
is cyclic.

Write $[x]$ for a nearest integer to $x$, with a fixed tie rule.
The main step $(a,J)$ has $W$ part~\eqref{eq:W}, and for every $l$
the following effect on $V$.
\[
\begin{array}{c|ccc}
 & i<a & i=a & i>a\\ \midrule
 \Delta X_{i,l} &0&1&0\\
 \Delta Y_{i,l} &[q_{i,l}/s_i]&0&0
\end{array}
\]
Give $G$ the graph distance defined by individual resets, main
steps and their inverses. On a directed move define $\sigma_j$ to be
$1$ for a main step with $a=j$, $-1$ for its inverse, and zero
otherwise. We treat moves as labeled, so all walks come with these
increments.

The point of~\eqref{eq:W} is that it also supplies approximate
heights. Define
\begin{equation}\label{eq:auxheight}
 t_i(v)=\frac{2B_1}{u_i}\left[\frac{u_i}{2B_1r}\right] w_i
          \pmod {2B_1}.
\end{equation}
This is well defined on $C_{u_i}$. The coefficient differs from
$1/r$ by at most $B_1/u_i$. On a main step its increment is within
$rB_1/u_i$ of $1$ for $i=a$, and at most $1/r+B_1/u_i$ in absolute
value for $i\in J$. It vanishes for other $i$ and on resets.
Thus for any one move $v\to v'$ we can choose lifts so that
\begin{equation}\label{eq:tsmall}
 |t_i(v')-t_i(v)-\sigma_i|<\nu .
\end{equation}
This precision suffices for a \emph{single} auxiliary height at a
time. The other heights will have the much smaller error
$\varepsilon$.
\newpage
\section{Small sums give real heights}\label{sec:heights}

For each $i,l$ take a table
\[
 \mathcal L_{i,l}:\prod_{j=1}^i C_{p_{j,l}}\longrightarrow\C^P .
\]
For every integer vector $\mathbf d=(d_1,\ldots,d_i)$ with $|d_j|\le D$ define
\begin{equation}\label{eq:test}
 F_i(v,\mathbf d)=\sum_{l=1}^M
 \mathcal L_{i,l}(X_{1,l}+d_1,\ldots,X_{i,l}+d_i)\,
 \phase(Y_{i,l}/q_{i,l}).
\end{equation}
The inputs in the table are reduced in their respective cyclic groups.
Call a vertex bad at $i$ if at least one of the vectors $F_i(v,\mathbf d)$
has norm at most $M^{1/4}$, and write $\Bad_i$ for this set. Put
\[
 U_j=\{v:\dist(v,\Bad_i)\le K\text{ for some }i\ge j\}.
\]
Distance to the empty set, or to a set in other components, is infinite.
The sets $U_1\supseteq\cdots\supseteq U_n$ depend on the tables.

\begin{lemma}\label{lem:height}
For a sufficiently large $P$ depending only on $n,D,K,\varepsilon$,
and all sufficiently large $M$, the tables can be chosen with every
entry of norm at most $\log M$ so that for each $j$ there is a real
function $h_j$ on $U_j$ satisfying
\begin{equation}\label{eq:h}
 |h_j(v')-h_j(v)-\sigma_j|\le\varepsilon
 \quad\text{on every move with both ends in }U_j .
\end{equation}
\end{lemma}

The use of the \emph{whole prefix} $X_{1,l},\ldots,X_{i,l}$ in
\eqref{eq:test} is essential to the argument. The bad index $i$
witnessing membership in $U_j$ can change along a walk.
Its table always records $X_{j,l}$. Consequently a walk that travels
far in direction $j$ must expose fresh randomness, even if each visit
to a bad set is witnessed at a different index or a different shift.
To turn this observation into a bound for \emph{all} closed walks,
we first show that too much net motion forces many small values
along a segment of prescribed length.

\begin{proof}
Let $A=2(K+D)+1$, and take an integer $P>10^4 n^2 A/\varepsilon$.
Choose all scalar components of all table entries independently,
with density $\pi^{-1}\exp(-|z|^2)$ on $\C$. The probability that
some entry has norm greater than $\log M$ is at most
\[
 nMP(M^3)^n\exp(-(\log M)^2/P)=o(1).
\]
Indeed at least one scalar component would have modulus greater
than $(\log M)/\sqrt P$.

\paragraph{From a walk to a list of tests.}
Define the $j$-drift of a walk to be the sum of its $\sigma_j$.
Suppose that a nonempty closed walk in $U_j$ has absolute
$j$-drift greater than $\varepsilon$ times its length. Reverse it
if necessary and repeat it periodically. For $m_*=\lfloor M/4\rfloor$
the average $j$-drift of segments of length $m_*$, over all starting
positions in one period, is greater than $\varepsilon m_*$.
Consequently one such segment has $j$-drift at least
$T=\lfloor\varepsilon M/100\rfloor$.

Along this segment stop at the first visits to the successive
drift levels
\[
 0,A,2A,\ldots,(J_*-1)A,\qquad J_*=\lfloor T/A\rfloor+1 .
\]
All visits exist since drift changes by at most one. At each visit
choose a witness walk of length at most $K$ from the current vertex
to a bad vertex, the corresponding index $i\ge j$ and a shift vector
$\mathbf d$ at which the test in~\eqref{eq:test} has norm at most $M^{1/4}$.

\newpage
\paragraph{Distinct random inputs.}
Fix a proposed starting vertex, segment, witness walks, indices and
shifts. Call the row number $l$ untouched if no reset in the segment
or in any of the witness walks changes a coordinate with row number
$l$, on \emph{any} axis. The number $h$ of untouched rows satisfies
\[
 h\ge M-m_*-KJ_*\ge M/2
\]
for large $M$, since $K<A$ and $J_*\le 1+T/A$.
On an untouched row the $j$th argument in the test at drift level
$bA$ has the form
\[
 X^{\rm start}_{j,l}+bA+c_b+d_{b,j}\pmod{p_{j,l}},
 \qquad |c_b|\le K,\quad |d_{b,j}|\le D,
\]
where $c_b$ is the $j$-drift of the witness walk. These arguments
are distinct for different $b$. Indeed $A>2(K+D)$, and the range
of the integer offsets has length at most $T+2(K+D)<p_{j,l}$.
Two tests with the same $i$ therefore read distinct entries of
$\mathcal L_{i,l}$. Tests with different $i$ use independent tables anyway.

Condition on all tables of the other rows. The $J_*$ vectors under
test are now independent translates of complex Gaussian vectors.
Each of their $P$ components is independent of the others and has
variance $h$, because all the coefficients in~\eqref{eq:test} have
modulus one. Its density is bounded by $1/(\pi h)$. A vector of norm
at most $M^{1/4}$ has every component in a disk of area $\pi M^{1/2}$.
Thus the probability of all the specified small values is at most
\[
 (2M^{-1/2})^{PJ_*}\le M^{-PJ_*/3}.
\]
This estimate concerns a \emph{fixed} list of moves, indices and
shifts. In particular, we never condition on a segment lying in
$U_j$. That event itself depends on the tables. We simply test all
lists that could witness such a segment.

\paragraph{Counting and integration.}
There are at most $M^{8nM}$ starting vertices for large $M$.
At each step there are at most $M^5$ moves, since there are
$2nM$ resettable coordinates of orders at most $M^3$, and the
number of main steps and inverses is fixed as $M$ grows.
The first visits are determined by the segment and $j$.
Each witness walk, bad index and shift vector costs at most
\[
 (K+1)M^{5K} n(2D+1)^n\le M^{5K+1}
\]
choices. In total there are at most
$nM^{8nM+5m_*+(5K+1)J_*}$ possibilities. For large $M$ this is
at most $nM^{(8n+4)M}$, using $m_*\le M/4$,
$J_*\le 1+T/A$ and $(5K+1)/A\le 3$.
Since $J_*\ge\varepsilon M/(200A)$, our choice of $P$
gives
\[
 \frac{PJ_*}{3}\ge \frac{P\varepsilon M}{600A}
 > \frac{10^4 n^2}{600} M > (8n+4)M .
\]
The union bound therefore tends to zero.

Fix tables obeying the norm bound for which no such list of small
values exists. Every closed walk in $U_j$ now has absolute $j$-drift
at most $\varepsilon$ times its length. Give each directed move
within $U_j$ weight $\sigma_j+\varepsilon$. No closed walk has
negative weight. In each component let $h_j$ be the minimum weight
of a path from a chosen basepoint. These minima exist since one may
delete closed subwalks. Appending a move gives the first inequality
below, and appending its reverse gives the second.
\[
 h_j(v')\le h_j(v)+\sigma_j+\varepsilon,\qquad
 h_j(v)\le h_j(v')-\sigma_j+\varepsilon .
\]
Together they give~\eqref{eq:h}.
\end{proof}
\newpage
\section{Combining the rotations}\label{sec:assembly}

Fix the tables of Lemma~\ref{lem:height}. Following the use of levels
in~\cite[\S6]{First}, define
\begin{equation}\label{eq:level}
 \ell(v)=\max\left(\{0\}\cup
   \{ i-\dist(v,\Bad_i)/R:1\le i\le n\}\right)\in[0,n].
\end{equation}
It changes by at most $1/R$ on a move. We will use the description
at level $k$, $0\le k\le n$, on the set
\[
 A_k=\{v:|\ell(v)-k|<1\}.
\]
There are two facts about $A_k$.
\begin{itemize}
\item If $k\ge1$, a vertex in $A_k$ has $\ell(v)>k-1$. Thus some
index $i\ge k$ in~\eqref{eq:level} has $\dist(v,\Bad_i)\le nR=K$.
It follows that $A_k\subseteq U_j$ for every $j\le k$.
\item If $k<n$, a vertex in $A_k$ has $\ell(v)<k+1$ and hence is
not bad at $k+1$. Every vector in the corresponding array is large.
\end{itemize}

For a main step write $b=1$, for its inverse $b=-1$, and for a reset
$b=0$. Thus $b=\sum_{j=1}^n\sigma_j$. We will construct
$g_k:A_k\to S^3$ satisfying
\begin{equation}\label{eq:local}
 \norm{g_k(v')-\zeta_{m_1}^{\,b}g_k(v)}<2\rho_1
 \qquad (v,v'\in A_k\text{ joined by a move}).
\end{equation}

\subsection{The large array}
First let $k<n$ and put $i=k+1$. On $A_k$ define
\[
 Z_v(d_1,\ldots,d_i)=
 \Psi_i\left(\frac{F_i(v,\mathbf d)}{\norm{F_i(v,\mathbf d)}}\right)\in S^3,
 \qquad |d_j|\le D .
\]
For a move from $v$ to $v'$ write
$\sigma_{\le i}=(\sigma_1,\ldots,\sigma_i)$ and
$b_{>i}=\sum_{j>i}\sigma_j$. Whenever both indices are in range,
\begin{equation}\label{eq:array}
 \norm{Z_{v'}(\mathbf d-\sigma_{\le i})
         -\zeta_{m_{i+1}}^{\,b_{>i}}Z_v(\mathbf d)}<\rho_{i+1}
\end{equation}
for all sufficiently large $M$.

Indeed, on a main step of axis $a\le i$ the displacement $d_a\mapsto
d_a-1$ cancels the increment of $X_{a,l}$ in every row, and $Y_{i,l}$
does not change. On an axis $a>i$ all the table arguments are fixed,
and the phase of each summand is multiplied by a number within
$\pi/M^2$ of $\zeta_{s_i}$. The inverse steps give the inverse
translations and rotations. A reset affects at most one summand.
Thus before normalization the error in the comparison with multiplier
$\zeta_{s_i}^{\,b_{>i}}$ is at most
$2\log M+\pi M(\log M)/M^2$. Since both norms exceed $M^{1/4}$,
the error after normalization tends to zero uniformly, using
\[
 \left\|\frac{x}{\norm{x}}-\frac{y}{\norm{y}}\right\|
 \le \frac{2\norm{x-y}}{\min(\norm x,\norm y)}
 \qquad(x,y\ne0).
\]
Equation~\eqref{eq:big} and the uniform continuity of the finitely many fixed
$\Psi_i$ give~\eqref{eq:array}.

\subsection{Removing the translated indices}
For $v\in A_k$ set
\[
 \theta_j(v)=h_j(v)\quad(1\le j<i),\qquad \theta_i(v)=t_i(v).
\]
Starting with $Z_v$, eliminate indices $d_1,\ldots,d_i$ in this order.
To eliminate $d_j$, hold the remaining indices fixed, put
$a=i+1-j$, and apply $\mathcal I_a$ with argument $\theta_j(v)$ to
the array in $d_j$ restricted to $|d_j|\le B_a+2$. Denote the
final unit vector by $Z_v^*$.

\newpage
\noindent
Immediately before this operation the
rotation order is $m_{a+1}$ and the error bound is
$\rho_{a+1}=c_a/2$. For the first operation this is~\eqref{eq:array}.
Compare the two arrays at remaining indices $d_l$ and
$d_l-\sigma_l$ for $l>j$. The entries in the current variable
satisfy~\eqref{eq:match} with $e=\sigma_j$ and exponent $b_{>i}$.
For $j<i$, \eqref{eq:h} gives the required height error
$\varepsilon<c_a$. For $j=i$ the operation is $\mathcal I_1$, so
\eqref{eq:tsmall} supplies exactly the required precision $\nu<c_1$.
Lemma~\ref{lem:interpolate} therefore gives the comparison with
order $m_a$ and error less than $\rho_a$, uniformly in all remaining
matched indices. Induction proves
\[
 \norm{Z_{v'}^*-\zeta_{m_1}^{\,b_{>i}}Z_v^*}<\rho_1 .
\]
In particular, errors in the auxiliary coordinate $t_i$ never pass
through a map chosen after the number of axes was fixed.

Now put
\begin{equation}\label{eq:phase}
 g_k(v)=
 \phase\left(\frac{h_1(v)+\cdots+h_k(v)+t_i(v)}{m_1}\right) Z_v^* .
\end{equation}
The exponential is well defined since $m_1\mid 2B_1$.
It supplies the rotation for the complementary axes $1,\ldots,i$,
with error bounded by $2\pi(n\varepsilon+\nu)<\rho_1$.
This proves~\eqref{eq:local}. At level $k=n$ use just
\[
 g_n(v)=\phase\left(\frac{h_1(v)+\cdots+h_n(v)}{m_1}\right)(1,0).
\]
Inequality~\eqref{eq:h} immediately gives~\eqref{eq:local} here too.

\subsection{Passing between levels}
Put $\beta(\ell(v)-k)g_k(v)$ in the block of $\C^2\oplus\C^2$
indexed by the parity of $k$ whenever the weight is positive.
There is at most one such $k$ per block. Put zero in any unused
block, obtaining a unit vector $z(v)\in S^7$.
Across one move, a weight changes by at most $\pi/(2R)<\rho_1$.
A level present at both endpoints contributes at most $3\rho_1$
to the error in comparing $z(v')$ with $\zeta_{m_1}^{\,b}z(v)$,
by~\eqref{eq:local}. A level present at just one endpoint contributes
at most $\rho_1$. At most four levels occur in the union, so the
total error is less than $\tau$.

Consequently $f=\Phi_0\circ z$ satisfies~\eqref{eq:basic}. The argument
of Section~\ref{sec:finite} proves Proposition~\ref{prop:finite}.
\hfill$\square$

\paragraph{Why the order of choices matters.}
If we summed all $n$ approximate heights from $W$, their errors
could accumulate to $n\nu$. But $n$ was itself chosen in response
to $\nu$. Only $t_{k+1}$ occurs
in~\eqref{eq:phase}. The full prefix in~\eqref{eq:test} supplies
each of the other heights with whatever precision is required after
$n$ is known. Increasing $P$ to obtain this precision changes the
maps~\eqref{eq:big}, but their input errors can be made arbitrarily
small by increasing $M$ last.
\section{One coloring on the integers}\label{sec:integer}

We use Proposition~\ref{prop:finite} at successively finer accuracies.
The construction will give a single map $V:\Z\to S^2$ with the
following stronger form of edge separation.
\begin{equation}\label{eq:strong}
 \sup_{x\in\Z}\norm{V(x+s)+V(x)}\le 1/32\quad(s\in S),
 \qquad
 \lim_{\substack{|s|\to\infty\\s\in S}}
   \sup_{x\in\Z}\norm{V(x+s)+V(x)}=0 .
\end{equation}

\subsection{Adding the rotations}
Let $w_*=(1,0)\in S^3$ and $z_*=(w_*,0)\in S^7$.
Start a new sequence of orders with $b_0=4$. For $j\ge1$ take
$\Phi_j:S^{15}\to S^3$ from Lemma~\ref{lem:sphere} with output
order $b_{j-1}$ and input order $b_j$. Using a unitary transformation
of the output, arrange $\Phi_j(z_*\otimes w_*)=w_*$. Put
\[
 P_j(z,w)=\Phi_j(z\otimes w),\qquad z\in S^7,\quad w\in S^3 .
\]
The tensor belongs to the unit sphere of $\C^4\otimes\C^2=\C^8$.
Since the scalars multiply in the tensor product,
\begin{equation}\label{eq:product}
 P_j(\zeta_{b_j}^{\,a}z,\zeta_{b_j}^{\,c}w)
        =\zeta_{b_{j-1}}^{\,a+c}P_j(z,w)
 \qquad(a,c\in\Z).
\end{equation}

Identify $(z_1,z_2)\in S^3$ with the unit quaternion
$u=z_1+\mathbf j z_2$, so simultaneous multiplication by $\ii$
acts by right multiplication by $\mathbf i$. The Hopf map
\[
 H(u)=u\mathbf j u^{-1}\in S^2
\]
takes values in the imaginary unit sphere and satisfies
$H(u\mathbf i)=-H(u)$. Define
\[
 H_p(z_1,\ldots,z_p,w)=
 H\big(P_1(z_1,P_2(z_2,\ldots,P_p(z_p,w)\ldots))\big),
\]
where the $z_j$ now denote points of $S^7$.
Multiplying any one $z_j$ by $\zeta_{b_j}$ negates $H_p$,
by~\eqref{eq:product}.

Set $\alpha_j=2^{-j-5}$. By uniform continuity of $H_j$ on its compact
domain, choose $0<\delta_j<1$ so that changing its $j$th argument by
less than $\delta_j$ changes the output by less than $\alpha_j$.
This same bound holds in \emph{every} $H_p$ with $p\ge j$.
Indeed the entire expression after the $j$th argument supplies a
single point of $S^3$ in the last slot of $H_j$.

\subsection{Periods and steps}
We construct maps $z_j:\Z\to S^7$ of periods $T_j$ and finite sets
of steps $S_j$. Start with
\[
 T_1=b_1,\qquad z_1(x)=\zeta_{b_1}^{\,x}z_*,
 \qquad S_1=\{1\}.
\]
For $j\ge2$ take $\eta_j=1/(16j)$. Use
Proposition~\ref{prop:finite} with order $b_j$, dimension $j+1$,
radius $\eta_j$ and error $\delta_j$ to obtain $Q_j,E_j,f_j$.
By a unitary change assume $f_j(0)=w_*$. Keep the signed representatives
\[
 D_j=\{a\in\Z: |a|<\eta_j Q_j,\ a\bmod Q_j\in E_j\}.
\]
For every $\gamma\in\T^j$ there is $a\in D_j$ with
\begin{equation}\label{eq:lift}
 \norm{a\gamma}_\infty<3\eta_j/2 .
\end{equation}
Indeed apply~\eqref{eq:hit} to the character with first coordinate
$1/Q_j$ on the generator and the others nearest multiples of $1/Q_j$
to the entries of $\gamma$. The first coordinate supplies the
representative $a$ above. The rounding error in each remaining
coordinate is at most $|a|/(2Q_j)$.

At each integer $t$ put $f_j(\lfloor t/2\rfloor\bmod Q_j)$ in the
copy of $\C^2$ indexed by $t\bmod2$ in $\C^4$, and zero in the
other copy. Denote this point by $G_j(t)$. Interpolate for $0\le u\le1$
by
\[
 G_j(t+u)=\cos(\pi u/2)\,G_j(t)+\sin(\pi u/2)\,G_j(t+1).
\]
The two endpoints are orthogonal, so $G_j$ takes values in $S^7$,
has period $2Q_j$, and is $2$-Lipschitz on $\R$. Translation by $2a$
preserves the two copies and translates their arguments by $a$.
The errors at consecutive endpoints are in orthogonal blocks, giving
\begin{equation}\label{eq:continuous}
 \norm{G_j(y+2a)-\zeta_{b_j}G_j(y)}<\delta_j
 \qquad(y\in\R,\ a\in D_j).
\end{equation}

Choose an integer $L_j>2/\delta_j$ and set
\begin{equation}\label{eq:stages}
 T_j=2L_j Q_j T_{j-1},\qquad
 z_j(x)=G_j\left(\frac{x}{L_jT_{j-1}}\right),\qquad
 S_j=2L_jT_{j-1} D_j .
\end{equation}
The period assertion follows at once, and $z_j(0)=z_*$.
Each $s\in S_j$ is nonzero and $|s|<T_j$. Translation by $s$ fixes
every earlier $z_i$, changes $z_j$ to within $\delta_j$ of
$\zeta_{b_j}z_j$ by~\eqref{eq:continuous}, and changes any later
$z_l$ by at most
\[
 \frac{2|s|}{L_lT_{l-1}}<\delta_l .
\]
These assertions also hold for $j=1$.

\subsection{The limit and its four colors}
Let $S=\bigcup_{j\ge1}(S_j\cup(-S_j))$. It contains $1$ and is
Bohr recurrent. Given finitely many frequencies $\gamma$, take
arbitrarily large $j$ and apply~\eqref{eq:lift} to
$2L_jT_{j-1}\gamma$ padded with zeros to dimension $j$.

Put $V_p(x)=H_p(z_1(x),\ldots,z_p(x),w_*)$. If $|x|<T_p$ and $l>p$,
then $\norm{z_l(x)-z_*}<\delta_l$. Since $P_l(z_*,w_*)=w_*$, it follows
that $\norm{V_l(x)-V_{l-1}(x)}<\alpha_l$. Thus $V(x)=\lim_p V_p(x)$
exists, with error at most $\sum_{l>p}\alpha_l$ when $|x|<T_p$.

For $s\in S_j$ and $p\ge j$, compare $V_p(x+s)$ with the value
obtained from $V_p(x)$ by rotating its $j$th input exactly.
This value is $-V_p(x)$. Changing the inputs one at a time gives
\[
 \norm{V_p(x+s)+V_p(x)}\le\sum_{l=j}^p\alpha_l .
\]
The estimate passes to the limit and holds for negative steps by
translation. This proves~\eqref{eq:strong}, since each $S_j$ is finite.

Identify the imaginary three-space isometrically with the hyperplane
$\{x\in\R^4:\sum_i x_i=0\}$ by the map
\[
 (a,b,c)\longmapsto\tfrac12(a+b+c,\ a-b-c,\ -a+b-c,\ -a-b+c).
\]
For a unit vector $v$ in this subspace,
$a=\max_i v_i$ satisfies
\[
 1+4a^2=\sum_i(a-v_i)^2\le\left(\sum_i(a-v_i)\right)^2=16a^2 .
\]
Hence $a\ge1/\sqrt{12}$. Approximate $V(x)$ within $1/32$ and color
$x$ by a largest coordinate of the approximation, breaking ties by index.
The corresponding true coordinate is at least $1/\sqrt{12}-1/16$.
If two points have the same color, the norm of the sum of their
vectors is therefore greater than $1/32$. This is impossible on
an edge by~\eqref{eq:strong}.

\subsection{Effectivity}
Here are details ensuring that the construction is computable.
The proof of Lemma~\ref{lem:sphere} gives explicit input orders.
For the maps $\Phi_j$ used in this section, enumerate rational
polynomial maps $P$ in real coordinates and form the equivariant average
\[
 \widetilde P(z)=\frac{1}{b_j}\sum_{a=0}^{b_j-1}
       \zeta_{b_{j-1}}^{-a} P(\zeta_{b_j}^{\,a}z).
\]
By uniform polynomial approximation of the continuous map in the
lemma, some such average has norm greater than $1/2$ throughout the
sphere. This strict lower bound can be certified by testing successively
finer finite nets with a derivative bound on the ambient unit ball.
For example, round unit vectors in $\R^{16}$ to the nearest dyadic
grid points of mesh $2^{-k}$ and normalize the nonzero grid points
in $[-1,1]^{16}$. This gives a finite algebraic $4\cdot 2^{-k}$-net
for $k\ge3$, since normalization at most doubles the rounding error.
Dovetail the tests for the different polynomials. Normalization and
the unitary adjustment at the basepoint give effective maps and
moduli of continuity, hence one can choose rational $\delta_j>0$.

There is no need to find the random tables algorithmically. Enumerate
finite $Q,E$ and maps with algebraic unit-vector values. For fixed $Q$
there are only $Q^{j+1}$ homomorphisms to check. For rational $\eta_j$
and $\delta_j$, all comparisons in~\eqref{eq:hit} and~\eqref{eq:rotate}
are decidable by real algebraic arithmetic. The strict inequalities and density of algebraic points
give termination. The basepoint adjustment can again be made
algebraically. By~\eqref{eq:stages} every step at stage $j\ge2$
has absolute value at least $2L_jT_{j-1}$, so membership in $S$ is
decidable. The tail estimate gives the required approximations for
the coloring, using rational vectors to make the tie rule decidable.
This proves Theorem~\ref{thm:main} subject to Lemma~\ref{lem:sphere}.
\newpage
\section{Proof of the cyclic sphere lemma}\label{sec:top}

We give the obstruction argument in order to specify the dependence
of the cyclic order on the dimension. It is the variant of
\cite[\S7]{First} with a rotation of $S^3$ as target action. Here
the action on the homotopy groups is trivial, which simplifies the
calculation.

Each time we increase the dimension by one we are free to replace
the group $C_q$ by $C_{q^2}$. This leaves the prescribed rotation of
the target unchanged. The obstruction to extension lies in a cohomology
group, and the reduction from the larger group to the smaller one
kills every obstruction class in the degrees we need. We first verify
this algebraic fact.

\subsection{Increasing the group order}
For a multiple $q$ of $m$ let $E_q$ be the simplicial join of
countably many copies of the discrete group $C_q$, with its weak
simplicial topology. A simplex uses at most one vertex from each
copy and is ordered by the indices of the copies. The group acts by
adding one to all labels, freely on simplices and preserving the
order. Its action on $S^3$ is through reduction to $C_m$ and
multiplication by $\zeta_m$. Write $E_q^{(a)}$ for the $a$-skeleton.

Let $A$ be any abelian group with trivial action. We claim that
the reduction $E_{q^2}\to E_q$ induces the zero map on cohomology of
equivariant cochains with values in $A$ in every degree $a\ge4$.
Here an equivariant cochain is a cochain on ordered simplices whose
values are unchanged by the group action.

The augmented simplicial chains of $E_q$ form a free resolution
of $\Z$ over $\Z[C_q]$. Exactness follows by coning any finite cycle
to a vertex in a fresh join factor. To compute the induced map use
the periodic resolution~\cite[Calculation~6.2.1]{Wei}, with one free
generator in each degree and differentials given by multiplication by
\[
 u-1\quad\text{in odd degrees},\qquad
 N_q=1+u+\cdots+u^{q-1}\quad\text{in positive even degrees},
\]
where $u$ generates $C_q$. Indeed, the kernel of $u-1$ is generated
by $N_q$, and the kernel of $N_q$ is the augmentation ideal.

Under reduction of the group rings from $C_{q^2}$ to $C_q$ the odd
differential stays the same and $N_{q^2}$ goes to $qN_q$.
Consequently the map sending the generator in degree $a$ to
$q^{\lfloor a/2\rfloor}$ times the generator downstairs is a chain
map lifting the identity on $\Z$. In the first few degrees the
multipliers are
\[
\begin{array}{c|rrrrrrr}
 a&0&1&2&3&4&5&6\\ \midrule
 q^{\lfloor a/2\rfloor}&1&1&q&q&q^2&q^2&q^3
\end{array}
\]
This map computes the reduction on the join resolutions by the comparison theorem for resolutions
\cite[Theorem~2.2.6 and \S6.7]{Wei}. More explicitly, one may compare
the resolutions in both directions over each group ring and then
compare the resulting two composites over the reduction. The target
complex, restricted along reduction, remains exact. Freeness of the
source allows the construction of a chain homotopy on successive
generators, since at every stage the difference still to be filled
is a cycle.

For trivial coefficients the cochain differentials alternate between
zero and multiplication by $q$. Accordingly the groups in positive
odd and even degrees are respectively $A[q]=\{x:qx=0\}$ and $A/qA$.
In odd degrees $a\ge5$ the multiplier $q^{\lfloor a/2\rfloor}$ kills
$A[q]$. In even degrees $a\ge4$ it sends every representative into
$q^2 A$, hence to zero in $A/q^2 A$. This proves the claim, including
for coefficient groups with torsion.

\newpage
\subsection{Extending over the next dimension}
Since $S^3$ is $2$-connected, there is an equivariant map
$E_m^{(3)}\to S^3$. Extend one simplex at a time through dimension
three on representatives of the orbits, and translate each extension.

Suppose $a\ge4$ and we have obtained an equivariant map
$f:E_q^{(a-1)}\to S^3$. Assign to each oriented $a$-simplex the
homotopy class of $f$ on its boundary, in
$A=\pi_{a-1}(S^3)$. The basepoint identifications are canonical by
simple connectivity. Scalar rotations of $S^3$ are homotopic to the
identity, so act trivially on $A$. The assignment is thus an equivariant
cochain $o$.

We recall the two facts about this obstruction used here, cf.\
\cite[Theorem~18.4]{Pow} for the ordinary cellular argument.
\begin{enumerate}
\item The cochain $o$ is a cocycle. To check on one $(a+1)$-simplex,
homotope the map on its $(a-1)$-skeleton to be constant on the
closed star of one vertex in that skeleton. The star is contractible
and the homotopy extends by the homotopy extension property for a
simplicial pair. This local computation requires no equivariance.
The star contains the whole $(a-2)$-skeleton. Each oriented
$(a-1)$-face now gives a sphere map, and the boundary class of
each $a$-face is the signed sum of the classes of its faces, by
collapsing their common lower skeleton. In the alternating sum for
the $(a+1)$-simplex every class occurs twice with opposite signs.
\item Changing $f$ in the interiors of the $(a-1)$-simplices can
add any equivariant coboundary to $o$. For a given equivariant
$(a-1)$-cochain, pinch off a small ball in the interior of each
representative simplex and insert the indicated sphere map there.
This keeps the boundary fixed. Translate on each orbit.
The addition law on homotopy groups gives exactly the sum with
incidence signs on each $a$-simplex.
\end{enumerate}

Pull $f$ back to $E_{q^2}^{(a-1)}$ by reduction of labels. Its
obstruction is the pullback of $o$, since reduction preserves each
simplex's dimension and order. Its cohomology class vanishes by the
calculation above. Thus the pulled-back cochain equals $\delta b$
for some equivariant $(a-1)$-cochain $b$, with $\delta$ the simplicial
coboundary. Applying the second fact with $-b$ makes every boundary
class zero. Fill the $a$-simplices on orbit
representatives and translate, obtaining an equivariant map
$E_{q^2}^{(a)}\to S^3$.

\subsection{Returning to the sphere}
Iterating for $a=4,\ldots,2D-1$ gives an equivariant map
$E_s^{(2D-1)}\to S^3$ at order
\[
  s=m^{2^{\max(0,2D-4)}}.
\]
For $D=1,2$ the initial map on the $3$-skeleton already suffices.

The sphere $S^{2D-1}$ with simultaneous scalar rotation is the join of
$D$ circles with their order-$s$ rotations. Use regular $s$-gons
and identify each boundary with the circle radially. In the join,
the square roots of the join weights give the moduli of the complex
coordinates. This gives a finite free simplicial model of the sphere
of dimension $2D-1$. In its barycentric subdivision send the vertex
for an original face of dimension $j$ to the $j$th copy of $C_s$
in $E_s$, numbering from zero. Label it by the unique group element
carrying a chosen orbit representative to that face. Uniqueness
holds because a face stabilizer would fix its barycenter.
Faces in a strict chain have distinct dimensions, so this defines
an equivariant simplicial map to $E_s^{(2D-1)}$. Composition proves
Lemma~\ref{lem:sphere} and completes the proof.
\hfill$\square$
\clearpage
\begingroup
\small
\setlength{\emergencystretch}{2em}
\phantomsection

\endgroup
\end{document}